\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Cutoff for random walks generated by the Ewens distribution}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}

\newcommand{\EE}{\mathrm E}
\newcommand{\cyc}{\mathrm{cyc}}
\newcommand{\tmix}{t_{\mathrm{mix}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\file}[1]{\texttt{#1}}

\title[Random walks generated by the Ewens distribution]{Cutoff for random walks generated by the Ewens distribution}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
We study a random walk on the symmetric group $S_n$. In every step the current permutation is multiplied by a random one,
which is chosen with probability proportional to $\theta^k$ if it has $k$ cycles. Here $\theta>1$ may depend on $n$.
\"Ozdemir proved a cutoff for $\theta=n$ and conjectured that the mixing time is bounded if $\theta=O(n^\beta)$ with
$\beta<1$, and that there is a cutoff at $\log n/\log(1+n/\theta)$ steps with a window of $1/\log(1+n/\theta)$ steps if
$n=O(\theta)$. We prove both parts. They follow from one statement for all $\theta>1$: the total variation distance to the
uniform distribution after $t$ steps tends to $1$ if $n(\theta/(n+\theta))^t\to\infty$, and to $0$ if
$n(\theta/(n+\theta))^t\to0$. This number is about the expected number of points that no step has moved. For
$\theta=n^\beta$ with $0<\beta<1$ the mixing time is $1/(1-\beta)$, rounded up, for all large $n$, unless $1/(1-\beta)$ is an
integer. After the upper bound lemma of Diaconis and Shahshahani the proof uses only the hook formula and a product formula for
the eigenvalues. We also explain how both parts of the conjecture can be derived from known bounds for the characters of
symmetric groups. The sharp statement for the range between the two parts seems to be new.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The walk}

Let $S_n$ be the group of all permutations of $\{1,\dots,n\}$, and let $\cyc(\sigma)$ be the number of cycles of the
permutation $\sigma$, where fixed points count as cycles. The \emph{Ewens distribution} with parameter $\theta>0$ is the
probability distribution
\begin{equation}\label{eq:ewens}
  P_\theta(\sigma)=\frac{\theta^{\cyc(\sigma)}}{\theta(\theta+1)\cdots(\theta+n-1)}\qquad(\sigma\in S_n).
\end{equation}
For $\theta=1$ it is the uniform distribution, and for $\theta>1$ it prefers permutations with many cycles. To draw a
permutation with this distribution, begin with the identity and go through $i=2,3,\dots,n$. For every $i$ do nothing with
probability $\theta/(\theta+i-1)$, and otherwise multiply by the transposition $(j\,i)$, where $j$ is uniformly distributed on
$\{1,\dots,i-1\}$. Every $\sigma\in S_n$ arises in exactly one way, with $n-\cyc(\sigma)$ transpositions, and this gives
\eqref{eq:ewens}.

\"Ozdemir \cite{Oz} studied the random walk on $S_n$ that starts at the identity and multiplies the current permutation
in every step by a new independent permutation with the distribution $P_\theta$. Here $\theta>1$, and $\theta$ may depend on
$n$. Let $P_\theta^{*t}$ be the distribution after $t$ steps, and let
\[
  d_n(t)=\frac12\sum_{\sigma\in S_n}\Bigl|P_\theta^{*t}(\sigma)-\frac1{n!}\Bigr|
\]
be its total variation distance to the uniform distribution. The number $d_n(t)$ does not increase with $t$. For fixed $n$
and $\theta$ it tends to $0$, because $P_\theta$ gives a positive probability to every permutation. For $0<\delta<1$ the
\emph{mixing time} $\tmix(\delta)$ is the least $t$ with $d_n(t)\le\delta$.

For example, let $n=3$ and $\theta=2$. The denominator in \eqref{eq:ewens} is $24$. The identity has the probability
$\frac8{24}$, each of the three transpositions has $\frac4{24}$, and each of the two cycles of length $3$ has
$\frac2{24}$. So $d_3(1)=\frac12\bigl(\frac4{24}+2\cdot\frac2{24}\bigr)=\frac16$. After $t$ steps the distance is
$\frac23\cdot4^{-t}$.

\subsection{The conjecture}

\"Ozdemir found the eigenvalues of this walk and proved two results \cite[Theorem 1.1]{Oz}. If $c>1$ and
$t\ge c(\theta^2+1)/2$, then $d_n(t)<C(\theta)e^{-c}$, where $C(\theta)$ depends only on $\theta$. So for fixed $\theta$ the mixing
time stays bounded as $n\to\infty$. For $\theta=n$, on the other hand, the distance falls from almost $1$ to almost $0$ near
the time $\log n/\log2$, within a bounded number of steps. Such a transition is called a cutoff. In general, walks that
depend on $n$ have a \emph{cutoff at $t_n$ with a window of size $w_n$} if $w_n/t_n\to0$ and
\begin{equation}\label{eq:cutoff}
  \lim_{g\to-\infty}\liminf_{n\to\infty}d_n(t_n+gw_n)=1,\qquad
  \lim_{g\to\infty}\limsup_{n\to\infty}d_n(t_n+gw_n)=0,
\end{equation}
see \cite{LPW}. Times that are not integers may be rounded up or down here. What we say holds in both cases. The paper
\cite{Oz} ends with the following conjecture.

\begin{conjecture}[\"Ozdemir {\cite[Conjecture 5.1]{Oz}}]\label{conj:Oz}
Let $P_\theta$ be the Markov chain on $S_n$ defined in \eqref{eq:ewens}.
\begin{enumerate}
\item[(i)] If $\theta(n)=\mathcal O(n^\beta)$ for some $\beta<1$, then the mixing time is bounded above by a constant
independent of $n$.
\item[(ii)] If $n=\mathcal O(\theta(n))$, then the chain has a total variation cutoff at
$t_n=\frac{\log n}{\log(n+\theta(n))-\log\theta(n)}$ with a window of size $\frac1{\log(n+\theta(n))-\log\theta(n)}$.
\end{enumerate}
\end{conjecture}

\subsection{The result}

\begin{theorem}\label{thm:main}
Let $n$ run through an infinite set of positive integers. For each of these $n$ let $\theta_n>1$ be a real number and
$t_n\ge1$ an integer, and put
\begin{equation}\label{eq:e}
  e_n=n\Bigl(\frac{\theta_n}{n+\theta_n}\Bigr)^{t_n}.
\end{equation}
Let $d_n(t)$ be the distance for the walk with the parameter $\theta_n$.
\begin{enumerate}
\item[(a)] If $e_n\to\infty$, then $d_n(t_n)\to1$.
\item[(b)] If $e_n\to0$, then $d_n(t_n)\to0$.
\end{enumerate}
\end{theorem}

There is no condition on the growth of $\theta_n$. Let $L_n=\log(1+n/\theta_n)=\log(n+\theta_n)-\log\theta_n$. Then
$e_n=ne^{-t_nL_n}$, and the critical number of steps is $\log n/L_n$.

\begin{corollary}\label{cor:main}
Conjecture~\ref{conj:Oz} is true. More precisely, the following holds.
\begin{enumerate}
\item[(i)] Let $0\le\beta<1$, $C>0$ and $T=\lfloor1/(1-\beta)\rfloor+1$. For every $\delta\in(0,1)$ there is an $n_0$ such that
$\tmix(\delta)\le T$ for all $n\ge n_0$ and all $\theta$ with $1<\theta\le Cn^\beta$. If $\theta_n=n^{\beta+o(1)}$ with
$0<\beta<1$, and $1/(1-\beta)$ is not an integer, then $\tmix(\delta)=T$ for every $\delta\in(0,1)$ and all sufficiently
large $n$.
\item[(ii)] If there is a constant $C$ with $n\le C\theta_n$ for all $n$, then the walks have a cutoff at $\log n/L_n$ with
a window of size $1/L_n$.
\item[(iii)] Let $\theta_n/n\to0$, and put $s_n=\log n/L_n$ and $\eta_n=L_n^{-1/2}$. Then $\eta_n\to0$, and as $n\to\infty$ we
have $d_n(\lfloor s_n-\eta_n\rfloor)\to1$ and $d_n(\lceil s_n+\eta_n\rceil)\to0$.
\end{enumerate}
\end{corollary}

Note that $T$ is the least integer greater than $1/(1-\beta)$. For fixed $\theta>1$ we can take $\beta=0$. Then two steps are
enough when $n$ is large, while $d_n(1)\to1$, as we shall see in Section~\ref{sec:corollary}. Part (iii) covers what lies
between the two parts of the conjecture. The two numbers of steps there differ by at most $2$ as soon as
$\eta_n<\frac12$. So for $\theta_n=o(n)$ the distance drops from almost $1$ to almost $0$ within one or two steps, even if the
number of steps before the drop tends to infinity.

The number $e_n$ has a simple meaning. A step leaves a given point in its place with probability $\theta/(\theta+n-1)$. Hence
the expected number of points that none of the $t$ steps has moved is $n(\theta/(\theta+n-1))^t$, which is close to $e_n$. A
uniformly distributed permutation has one fixed point on average. So if $e_n$ is large, the permutation after $t_n$ steps has
too many fixed points. This is how \"Ozdemir proved the lower bound for $\theta=n$, and it gives (a) in general. Part (b)
says that nothing else keeps the walk away from the uniform distribution.

If $\theta_n=(1+o(1))\frac{n^2}2$, then the expected number of transpositions in the description of a step above tends to $1$,
and the critical number of steps is $(\frac12+o(1))\,n\log n$. This is the cutoff time of the walk that is generated by
random transpositions \cite{DS}, an agreement that \"Ozdemir expected \cite[Section 5]{Oz}.

Table~\ref{tab:n20} contains some exact values for $n=20$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{rrrcc@{\qquad}rrrcc@{\qquad}rrrcc}
\toprule
$\theta$ & $t$ & $e\ $ & $d_n(t)$ & $P$ & $\theta$ & $t$ & $e\ $ & $d_n(t)$ & $P$ & $\theta$ & $t$ & $e\ $ & $d_n(t)$ & $P$\\
\midrule
 2 & 1 & 1.818 & .4187 & .3034 & 20 & 1 & 10.000 & .9963 & .9725 & 200 &  8 & 9.330 & .9846 & .9693\\
 2 & 2 & 0.165 & .0160 & .0158 & 20 & 2 &  5.000 & .8682 & .8319 & 200 & 16 & 4.353 & .8070 & .8036\\
 2 & 3 & 0.015 & .0008 & .0008 & 20 & 3 &  2.500 & .5858 & .5642 & 200 & 24 & 2.031 & .5150 & .5224\\
 5 & 1 & 4.000 & .8423 & .7050 & 20 & 4 &  1.250 & .3451 & .3484 & 200 & 32 & 0.947 & .2931 & .2983\\
 5 & 2 & 0.800 & .1897 & .1872 & 20 & 5 &  0.625 & .1840 & .1851 & 200 & 40 & 0.442 & .1469 & .1481\\
 5 & 3 & 0.160 & .0325 & .0323 & 20 & 6 &  0.312 & .0924 & .0926 & 200 & 48 & 0.206 & .0699 & .0701\\
 5 & 4 & 0.032 & .0054 & .0054 & 20 & 8 &  0.078 & .0222 & .0222 & 200 & 64 & 0.045 & .0152 & .0152\\
\bottomrule
\end{tabular}
\caption{The distance $d_n(t)$ for $n=20$, with $e=n(\theta/(n+\theta))^t$. The numbers $P$ are distances between two Poisson
distributions, which are explained in Section~\ref{sec:questions}.}
\label{tab:n20}
\end{table}

\subsection{What follows from general character bounds}\label{sec:known}

Random walks on $S_n$ whose steps are uniformly distributed on one conjugacy class have been studied since 1981, when
Diaconis and Shahshahani \cite{DS} proved the cutoff of random transpositions at $\frac12n\log n$ steps. Roichman \cite{Ro}
found the order of the mixing time for the classes of permutations with at least $\delta n$ fixed points, and M\"uller and
Schlage-Puchta \cite{MSP} did this for all classes. A cutoff is known for cycles of fixed length $k$ \cite{BSZ} and of
length $k=o(n)$ \cite{Ho}, for all classes of permutations that move $o(n)$ points (Berestycki and \c{S}eng\"ul \cite{BeS}),
and for all classes of permutations with at least $\delta n$ fixed points (Olesker-Taylor, Teyssier and Th\'evenin
\cite{OTT}). For permutations with few fixed points Larsen and Shalev \cite{LS} proved sharp character bounds, which Teyssier
and Th\'evenin \cite{TT} improved.

A step with the distribution $P_\theta$ is not uniformly distributed on one class. But we can condition on the classes
$C_1,\dots,C_t$ of the $t$ steps. Given these, the steps are independent and uniformly distributed on their classes. Let
$\chi^\lambda$ be the irreducible character of $S_n$ that belongs to the partition $\lambda$ of $n$, and
$f^\lambda=\chi^\lambda(1)$. The total variation distance is convex, and the upper bound lemma of Diaconis and Shahshahani holds
for products of elements of different classes \cite[Lemma 6.6]{LS}, \cite[Lemma 7.1]{TT}. This gives
\begin{equation}\label{eq:mixture}
  d_n(t)\le\EE\min\bigl\{1,\Sigma^{1/2}\bigr\}+\frac12\prod_{i=1}^{n-1}\Bigl|\frac{\theta-i}{\theta+i}\Bigr|^t,\qquad
  \Sigma=\frac14\sum_{\lambda\ne(n),(1^n)}(f^\lambda)^2\prod_{j=1}^t\Bigl(\frac{\chi^\lambda(C_j)}{f^\lambda}\Bigr)^2 .
\end{equation}
The last term comes from the sign of the permutation. It tends to $0$ if $e_n\to0$, see the end of Section~\ref{sec:column}.
From \eqref{eq:mixture} and known character bounds one quickly gets both parts of the conjecture.

\emph{Part} (i). Let $\theta_n\le Cn^\beta$ with $\beta<1$, and let $\eps>0$. In a permutation with the distribution $P_\theta$ the
expected number of points in cycles of length at most $1/\eps$ is $O(\theta)$. So with probability tending to $1$ there are at
most $n^{\beta+\eps}$ such points, and for these permutations $|\chi^\lambda(\sigma)|\le(f^\lambda)^{\beta+2\eps+o(1)}$ by the
theorem of Larsen and Shalev \cite[Theorem 1.1]{LS}. Liebeck and Shalev \cite{LiS} proved that the sum of $(f^\lambda)^{-s}$
over all $\lambda\ne(n),(1^n)$ tends to $0$ for every fixed $s>0$. Hence \eqref{eq:mixture} gives $d_n(t)\to0$ for every fixed
$t>1/(1-\beta)$. This is the first statement in Corollary~\ref{cor:main}(i), with the same number $T$. If one only asks for
some bounded number of steps, as the conjecture does, the bounds in \cite{MSP} are enough.

\emph{Part} (ii). Let $n\le C\theta_n$. By \cite[Theorem 1.1]{OTT} we have
$|\chi^\lambda(\sigma)|\le(f^\lambda)^{1-\log(n/F)/\log n}$ for all $\lambda$ and all permutations $\sigma$ with $F\ge\delta n$ fixed
points, if $n\ge n_0(\delta)$. The number of fixed points of a step has the mean $n\theta/(n+\theta-1)$ and a variance of at most
$2n^2/(n+\theta)$. So Chebyshev's inequality shows the following for the numbers $F_1,\dots,F_t$ of fixed points of the $t$
steps, if $t=O(\log n/L_n)$: with probability tending to $1$ all of them are at least $\delta n$ for a small $\delta$, and
$\sum_j\log(n/F_j)\ge tL_n-o(1)$. With \cite[Proposition 1.9]{TT}, which sharpens the theorem of Liebeck and Shalev,
\eqref{eq:mixture} gives $d_n(t_n)\to0$ whenever $e_n\to0$. Together with the lower bound from fixed points this is part (ii),
with the window. For random involutions, which are another mixture of classes, Teyssier \cite[Theorem 1.2]{Te26} used the bounds
of \cite{OTT} in a similar way.

\emph{Between the two parts.} Let $\theta_n=o(n)$, but such that the critical number of steps tends to infinity. The bound for
$|\chi^\lambda(\sigma)|$ in \cite[Theorem 1.6]{TT} contains a factor $(f^\lambda)^{O(1/\log n)}$ for every step. With this bound one
gets $d_n(t_n)\to0$ if $t_n(L_n-C')-\log n\to\infty$ for some constant $C'$. This shows a cutoff at $\log n/L_n$, but it is
weaker than Theorem~\ref{thm:main}(b), where $t_nL_n-\log n\to\infty$ is enough. For $\theta_n=n/\log n$ the difference is of
the order $\log n/(\log\log n)^2$ steps.

So the conjecture is within reach of known theorems, although we have not found these deductions in the literature. As far as we
know, three things are new here. The first is the sharp criterion for $\theta_n=o(n)$ when the critical number of steps tends to
infinity. The second is that for $e_n\to0$ the $L^2$ distance in \eqref{eq:S} tends to $0$ as well; this does not follow from
\eqref{eq:mixture}. The third is the proof. It is elementary, treats all sequences $\theta_n$ at the same time, and needs no bound
for single characters, but only the eigenvalues of the walk, for which there is a product formula.

\subsection{The idea of the proof}

By the upper bound lemma \cite{DS} it is enough to show that $\sum_{\lambda\ne(n)}(f^\lambda)^2\beta_\lambda^{2t}$ tends to $0$, where
$\beta_\lambda$ is the eigenvalue that belongs to $\lambda$. Both $f^\lambda$ and $\beta_\lambda$ are products over the cells of the
diagram of $\lambda$. We cut the diagram along its diagonal into arms, see Figure~\ref{fig:arms}. In a bound for
$f^\lambda|\beta_\lambda|^t$ the cell at place $s$ of an arm, counted from the diagonal, then contributes the factor
$\frac ns\bigl(\frac{\theta+s}{\theta+n}\bigr)^t=:e^{-W(s)}$, and a cell on the diagonal contributes
$n\bigl(\frac\theta{\theta+n}\bigr)^t=e_n$. This is Lemma~\ref{lem:arms}. The function $W$ first increases and then decreases, so it is
easy to bound from below. We divide the partitions into three classes. If the first row has at least $(1-\eps)n$ cells, the
other cells give the bound directly (Section~\ref{sec:near}). If the first column is so long, we use in addition that the walk
forgets its sign (Section~\ref{sec:column}). In all other cases every arm has at most $(1-\eps)n$ cells, and we compare the sum of
$W$ over the arms with an integral. This shows that $f^\lambda|\beta_\lambda|^t$ is exponentially small, while there are only
$e^{O(\sqrt n)}$ partitions (Section~\ref{sec:far}). Section~\ref{sec:corollary} derives the corollary from the theorem, and
Section~\ref{sec:lower} contains the proof of Theorem~\ref{thm:main}(a).

\section{Characters and eigenvalues}\label{sec:characters}

A partition $\lambda$ of $n$ is a sequence $\lambda_1\ge\lambda_2\ge\cdots\ge0$ of integers with sum $n$. We identify it with
its diagram, the set of all cells $(i,j)$ with $i\ge1$ and $1\le j\le\lambda_i$. So $\lambda_1$ is the length of the first row.
Let $\lambda'_j$ be the length of the $j$-th column. These numbers form the conjugate partition $\lambda'$. The \emph{content} of
the cell $u=(i,j)$ is $c(u)=j-i$. Its \emph{hook} consists of $u$, the cells to the right of $u$ in the same row and the cells
below $u$ in the same column. Let $h(u)$ be the number of these cells. The number $f^\lambda$ of standard tableaux of shape
$\lambda$ is given by the hook formula $f^\lambda=n!/\prod_{u\in\lambda}h(u)$. It is the degree of the irreducible character
$\chi^\lambda$ of $S_n$. For $\lambda=(n)$ this is the constant character $1$, and for $\lambda=(1^n)$ it is the sign.

\begin{lemma}[{\cite[Section 2.1]{Oz}}]\label{lem:eigenvalues}
For a partition $\lambda$ of $n$ let
\begin{equation}\label{eq:beta}
  \beta_\lambda=\prod_{u\in\lambda}(\theta+c(u))\Big/\prod_{i=0}^{n-1}(\theta+i).
\end{equation}
If $R$ is a representation of $S_n$ with the character $\chi^\lambda$, then $\sum_\sigma P_\theta^{*t}(\sigma)R(\sigma)$ is the
identity matrix multiplied by $\beta_\lambda^t$. In particular,
\begin{equation}\label{eq:trace}
  \sum_{\sigma\in S_n}P_\theta^{*t}(\sigma)\chi^\lambda(\sigma)=f^\lambda\beta_\lambda^t .
\end{equation}
\end{lemma}

\begin{proof}
\"Ozdemir derives this from the elements of Jucys and Murphy. It also follows from two formulas for the Schur function
$s_\lambda$. Let $\theta$ be a positive integer. At $x_1=\dots=x_\theta=1$, $x_{\theta+1}=x_{\theta+2}=\dots=0$ all power sums have the
value $\theta$, so $s_\lambda$ has the value $\frac1{n!}\sum_\sigma\chi^\lambda(\sigma)\theta^{\cyc(\sigma)}$, and by the hook-content
formula this is $\prod_u(\theta+c(u))/h(u)$ \cite[Sections 7.17 and 7.21]{St}. With the hook formula we get
\[
  \sum_{\sigma\in S_n}\theta^{\cyc(\sigma)}\chi^\lambda(\sigma)=f^\lambda\prod_{u\in\lambda}(\theta+c(u)).
\]
Both sides are polynomials in $\theta$, so this holds for all real $\theta$. This is \eqref{eq:trace} for $t=1$. Since $P_\theta$ is
constant on conjugacy classes, $\sum_\sigma P_\theta(\sigma)R(\sigma)$ is a multiple of the identity by Schur's lemma, and the
trace shows that the factor is $\beta_\lambda$. Finally, $R$ maps convolutions to products.
\end{proof}

Let
\begin{equation}\label{eq:S}
  S(t)=\sum_{\lambda\ne(n)}(f^\lambda)^2\beta_\lambda^{2t},\qquad\text{so that}\qquad 4\,d_n(t)^2\le S(t),
\end{equation}
where $\lambda$ runs through the partitions of $n$. The inequality is the upper bound lemma of Diaconis and Shahshahani
\cite{DS}, \cite[Chapter 3B]{Di}: by Plancherel's formula $S(t)=n!\sum_\sigma(P_\theta^{*t}(\sigma)-\frac1{n!})^2$, and we use the
inequality of Cauchy and Schwarz. Since $|\chi^\lambda(\sigma)|\le f^\lambda$ for all $\sigma$, we have $|\beta_\lambda|\le1$. So $S(t)$
does not increase with $t$. The $L^2$ distance $S(t)^{1/2}$ obeys the same law as $d_n(t)$: in case (b) of
Theorem~\ref{thm:main} we shall prove $S(t_n)\to0$, and in case (a) we have $S(t_n)\to\infty$, because the summand for
$\lambda=(n-1,1)$ is the square of the number $m$ in \eqref{eq:m}.

We write $L=\log(1+n/\theta)$, where $\theta=\theta_n$. From $x/(1+x)\le\log(1+x)\le x$ for $x\ge0$ and from $\theta>1$ we get
\begin{equation}\label{eq:L}
  \frac n{n+\theta}\le L\le\frac n\theta,\qquad L<\log(n+1).
\end{equation}

\section{From the theorem to the conjecture}\label{sec:corollary}

\begin{proof}[Proof of Corollary~\ref{cor:main}]
(i) We have $(1-\beta)T>1$. Suppose that the first claim is false for some $\delta$. Then there are integers $n_1<n_2<\cdots$ and
parameters $\theta_{n_j}\in(1,Cn_j^\beta]$ with $d_{n_j}(T)>\delta$. But
$n\bigl(\frac\theta{n+\theta}\bigr)^T\le n\bigl(\frac\theta n\bigr)^T\le C^Tn^{1-(1-\beta)T}\to0$ along this sequence, a contradiction to
Theorem~\ref{thm:main}(b).

This also bounds the mixing time for all $n$ and all $\theta\in(1,Cn^\beta]$ by a number that depends only on $\beta$, $C$ and
$\delta$. For $n<n_0$ we use that no permutation has a smaller probability than a cycle of length $n$, which has the
probability $1/((\theta+1)\cdots(\theta+n-1))$. For $\theta\le Cn^\beta$ this is at least $\kappa/n!$ with a $\kappa>0$ that
depends only on $n$, $\beta$ and $C$, and so $d_n(t)\le(1-\kappa)^t$.

Now let $\theta_n=n^{\beta+o(1)}$ with $0<\beta<1$. For every fixed $t$ we have $n(\theta_n/(n+\theta_n))^t=n^{1-(1-\beta)t+o(1)}$. If
$1/(1-\beta)$ is not an integer, then $(1-\beta)(T-1)<1<(1-\beta)T$. So $d_n(T-1)\to1$ and $d_n(T)\to0$ by
Theorem~\ref{thm:main}.

(ii) Here $L_n\le\log(1+C)$. Put $s_n=\log n/L_n$ and $w_n=1/L_n$. Then $w_n/s_n=1/\log n\to0$. For a real number $g$ let $t$ be
$s_n+gw_n$, rounded up or down. If $n$ is large, then $t\ge1$. Since $|tL_n-\log n-g|\le L_n$, the number
$e_n=ne^{-tL_n}$ satisfies
\begin{equation}\label{eq:window}
  (1+C)^{-1}e^{-g}\le e_n\le(1+C)e^{-g}.
\end{equation}
Suppose that the second limit in \eqref{eq:cutoff} is not $0$. Then there are $\delta>0$, numbers $g_j\to\infty$ and integers
$n_1<n_2<\cdots$ such that the distance for $n=n_j$ and $g=g_j$ is at least $\delta$ for every $j$. By \eqref{eq:window} the
numbers $e_{n_j}$ tend to $0$, a contradiction to Theorem~\ref{thm:main}(b). In the same way the first limit in
\eqref{eq:cutoff} follows from Theorem~\ref{thm:main}(a).

(iii) Since $\theta_n/n\to0$, we have $L_n\to\infty$. If $t=\lfloor s_n-\eta_n\rfloor$, then $tL_n\le\log n-L_n^{1/2}$ and
$e_n\ge e^{L_n^{1/2}}\to\infty$. So $d_n(t)\to1$ by Theorem~\ref{thm:main}(a) if $t\ge1$, and $d_n(0)=1-\frac1{n!}$. If
$t=\lceil s_n+\eta_n\rceil$, then $e_n\le e^{-L_n^{1/2}}\to0$, and Theorem~\ref{thm:main}(b) applies.
\end{proof}

For fixed $\theta>1$ one step is not enough. By the description of a step in the introduction, the number of cycles of a
permutation with the distribution $P_\theta$ is a sum of independent random variables which are $1$ with the probabilities
$\theta/(\theta+i-1)$, $1\le i\le n$, and $0$ otherwise. Its mean is asymptotic to $\theta\log n$, and its variance is not larger
than its mean. For the uniform distribution, which is the case $\theta=1$, the mean is asymptotic to $\log n$. By Chebyshev's
inequality the probability that there are more than $\frac{1+\theta}2\log n$ cycles tends to $1$ for $P_\theta$ and to $0$ for the
uniform distribution. Hence $d_n(1)\to1$. In this case $e_n\to\theta$ for $t=1$, so Theorem~\ref{thm:main} does not apply.

\section{The lower bound}\label{sec:lower}

In this section we prove Theorem~\ref{thm:main}(a). Let $e_n\to\infty$. We write $\theta$ and $t$ for $\theta_n$ and $t_n$. Since
$e_n\le n\theta/(n+\theta)<\theta$, we have $\theta\to\infty$. We claim that also
\begin{equation}\label{eq:small}
  t/\theta\to0 .
\end{equation}
For large $n$ we have $e_n\ge1$, which means $tL\le\log n$. With \eqref{eq:L} we get
$t/\theta\le\log n\,\bigl(\frac1\theta+\frac1n\bigr)$. This tends to $0$ along those $n$ for which $\theta\ge(\log n)^2$. If
$\theta<(\log n)^2$ and $n$ is large, then $L>\frac12\log n$. In this case $t=1$, and $t/\theta=1/\theta$ is small as well.

Let $F(\sigma)$ be the number of fixed points of $\sigma$. This is the character of the representation of $S_n$ by permutation
matrices. For $n\ge4$ we have
\[
  F=1+\chi^{(n-1,1)},\qquad F^2=2+3\chi^{(n-1,1)}+\chi^{(n-2,2)}+\chi^{(n-2,1,1)},
\]
see \cite[Section 4.1]{Oz}. The three characters have the degrees $n-1$, $n(n-3)/2$ and $(n-1)(n-2)/2$. The contents of the
cells that are not in the first row are $-1$ for $(n-1,1)$, then $-1,0$ for $(n-2,2)$, and $-1,-2$ for $(n-2,1,1)$. Put
$q=(\theta-1)/(\theta+n-1)$, and let $\EE$ refer to the walk after $t$ steps. By Lemma~\ref{lem:eigenvalues} we have
\begin{equation}\label{eq:m}
  \EE F=1+m\qquad\text{with}\qquad m=(n-1)\,q^t=(n-1)\Bigl(\frac{\theta-1}{\theta+n-1}\Bigr)^t
\end{equation}
and
\[
  \EE F^2=2+3m+\frac{n(n-3)}2\,q^t\Bigl(\frac\theta{\theta+n-2}\Bigr)^t+\frac{(n-1)(n-2)}2\,q^t\Bigl(\frac{\theta-2}{\theta+n-2}\Bigr)^t .
\]

First, $m\to\infty$. Indeed,
$q=\frac\theta{\theta+n}\bigl(1-\frac n{\theta(\theta+n-1)}\bigr)\ge\frac\theta{\theta+n}\bigl(1-\frac1\theta\bigr)$, and with
Bernoulli's inequality and \eqref{eq:small} we get $m\ge\frac{n-1}n\,e_n\bigl(1-\frac t\theta\bigr)\to\infty$.

Next we compare the last two terms of $\EE F^2$ with $m^2=(n-1)^2q^{2t}$. By \eqref{eq:small} we have
\[
  \Bigl(\frac\theta{\theta+n-2}\Bigr)^t=q^t\Bigl(1+\frac1{\theta-1}\Bigr)^t\Bigl(1+\frac1{\theta+n-2}\Bigr)^t\le q^te^{2t/(\theta-1)}=(1+o(1))\,q^t,
\]
and $0\le\frac{\theta-2}{\theta+n-2}\le q$ for $\theta\ge2$. Moreover, $n(n-3)$ and $(n-1)(n-2)$ are at most $(n-1)^2$. Hence
$\EE F^2\le2+3m+(1+o(1))m^2$. So the variance of $F$ is $\EE F^2-(1+m)^2\le1+m+o(m^2)$, and by Chebyshev's inequality the
probability of $F\le m/2$ is at most $(1+m+o(m^2))/(1+m/2)^2$. This tends to $0$.
A uniformly distributed permutation has one fixed point on average, so the probability that it has more than $m/2$ of them is
at most $2/m$ and tends to $0$. The set of all permutations with more than $m/2$ fixed points shows that $d_n(t_n)\to1$. This
proves Theorem~\ref{thm:main}(a).

\section{The upper bound: reductions}\label{sec:reductions}

In the rest of the proof let $e_n\to0$. We write $\theta=\theta_n$ and $x=n/\theta$, so that $L=\log(1+x)$. The numbers
$\log(1/e_n)=t_nL-\log n$ tend to infinity, and so do the numbers $\omega=\omega_n=\min\bigl\{\log(1/e_n),\frac13\log n\bigr\}$.
Let $t$ be the least positive integer with $tL\ge\log n+\omega$. Then $t\le t_n$. Since $S$ does not increase, $S(t_n)\le S(t)$, and by
\eqref{eq:S} it is enough to show that
\begin{equation}\label{eq:goal}
  S(t)\to0 .
\end{equation}
From now on $t$ has this meaning, and we put $\gamma=tL-\log n$. When we say that something holds \emph{for $n$ large}, we mean
that it holds for all $n\ge n_0$, where $n_0$ may depend on the sequences $\theta_n$ and $\omega_n$ and on a number $\eps$ that will
be fixed later, but not on the partitions that occur. For $n$ large we have
\begin{gather}
  \log n+\omega\le tL\le\log n+\omega+L\le3\log(n+1),\qquad\gamma\ge\omega,\label{eq:A1}\\
  t\ge2,\qquad\text{and}\quad t=2\quad\text{if }\theta<n^{1/3},\label{eq:A2}\\
  \frac{tn}{n+\theta}\le tL\le3\log(n+1),\qquad\frac t\theta\le2 .\label{eq:A3}
\end{gather}
The bounds for $tL$ follow from the choice of $t$ and from \eqref{eq:L}. Since $L<\log(n+1)<\log n+\omega$ for $n$ large, we have
$t\ge2$. If $\theta<n^{1/3}$, then $2L>2\log(n^{2/3})=\frac43\log n\ge\log n+\omega$, so $t=2$ and $t/\theta<2$. If
$\theta\ge n^{1/3}$, then the first part of \eqref{eq:A3} gives $t/\theta\le3\log(n+1)\bigl(\frac1\theta+\frac1n\bigr)$, which tends to
$0$.

For $0<s\le n$ let
\begin{equation}\label{eq:W}
  W(s)=t\log\frac{\theta+n}{\theta+s}-\log\frac ns,\qquad\text{so that}\qquad
  e^{-W(s)}=\frac ns\Bigl(\frac{\theta+s}{\theta+n}\Bigr)^t .
\end{equation}
We have $W(n)=0$ and $W'(s)=\frac1s-\frac t{\theta+s}=\frac{\theta-(t-1)s}{s(\theta+s)}$. So $W$ increases up to the point
$\theta/(t-1)$ and decreases after it. Therefore
\begin{equation}\label{eq:unimodal}
  W(s)\ge\min\{W(u),W(v)\}\qquad\text{for }0<u\le s\le v\le n .
\end{equation}

\section{Arms}\label{sec:arms}

Let $\kappa$ be a partition of a positive integer $k$, and let $r=r(\kappa)$ be the number of its cells $(j,j)$ on the diagonal.
The cells $(i,j)$ with $i,j\le r$ form the \emph{Durfee square} of $\kappa$. So $r^2\le k$. For $1\le j\le r$ there are
$a_j=\kappa_j-j$ cells to the right of $(j,j)$ in the $j$-th row and $b_j=\kappa'_j-j$ cells below $(j,j)$ in the $j$-th column.
We call these $2r$ sets of cells, some of which can be empty, the \emph{arms} of $\kappa$, and $a_j$ and $b_j$ their
\emph{lengths}, see Figure~\ref{fig:arms}. Since $a_1>a_2>\dots>a_r\ge0$ and $b_1>b_2>\dots>b_r\ge0$, every number is the length of
at most two arms. The sum of the lengths is $k-r$. We say that the $s$-th cell of an arm, counted from the diagonal, is at
\emph{place} $s$. Its content is $s$ if the arm lies to the right of the diagonal, and $-s$ if the arm lies below it.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.52]
  \fill[black!20] (0,-1) rectangle (1,0);
  \fill[black!20] (1,-2) rectangle (2,-1);
  \fill[black!20] (2,-3) rectangle (3,-2);
  \foreach \j/\s in {1/0,2/1,3/2,4/3,5/4,6/5,7/6,8/7} {
    \draw (\j-1,-1) rectangle (\j,0);
    \node at (\j-0.5,-0.5) {\small $\s$};
  }
  \foreach \j/\s in {1/1,2/0,3/1,4/2,5/3,6/4} {
    \draw (\j-1,-2) rectangle (\j,-1);
    \node at (\j-0.5,-1.5) {\small $\s$};
  }
  \foreach \j/\s in {1/2,2/1,3/0,4/1,5/2} {
    \draw (\j-1,-3) rectangle (\j,-2);
    \node at (\j-0.5,-2.5) {\small $\s$};
  }
  \foreach \j/\s in {1/3,2/2,3/1} {
    \draw (\j-1,-4) rectangle (\j,-3);
    \node at (\j-0.5,-3.5) {\small $\s$};
  }
  \foreach \j/\s in {1/4,2/3} {
    \draw (\j-1,-5) rectangle (\j,-4);
    \node at (\j-0.5,-4.5) {\small $\s$};
  }
  \draw (0,-6) rectangle (1,-5);
  \node at (0.5,-5.5) {\small $5$};
  \draw (0,-7) rectangle (1,-6);
  \node at (0.5,-6.5) {\small $6$};
  \draw[very thick] (0,-3) rectangle (3,0);
  \node[right] at (8.2,-0.5) {$a_1=7$};
  \node[right] at (6.2,-1.5) {$a_2=4$};
  \node[right] at (5.2,-2.5) {$a_3=2$};
  \node[right] at (3.2,-3.5) {$b_3=1$};
  \node[right] at (2.2,-4.5) {$b_2=3$};
  \node[right] at (1.2,-6.5) {$b_1=6$};
\end{tikzpicture}
\caption{The partition $(8,6,5,3,2,1,1)$ of $26$. The thick lines show its Durfee square, with side $r=3$. The three gray
cells form the diagonal, and every other cell contains its place $s$ on its arm. The six arms have the lengths $7,4,2$ (to the
right) and $6,3,1$ (below), with the sum $26-3$.}
\label{fig:arms}
\end{figure}

The hook of the cell at place $s$ of an arm of length $l$ contains this cell and the $l-s$ cells of the arm that come after
it. So the product of the numbers $h(u)$ over the cells $u$ of this arm is at least $l!$, and the hook formula gives
\begin{equation}\label{eq:dim}
  f^\kappa\le\frac{k!}{\prod_ll!},
\end{equation}
where $l$ runs through the lengths of the $2r$ arms. The number $(k-1)!/\prod_ll!$ is the virtual degree of Larsen and Shalev
\cite{LS}, who also compared it with $f^\kappa$ from the other side. If $k\le n$, let $W(\kappa)=\sum_l\sum_{s=1}^lW(s)$ be the
sum of $W$ over the places of all cells of $\kappa$ that are not on the diagonal. Let
\[
  Q(\lambda)=f^\lambda|\beta_\lambda|^t\quad\text{for partitions $\lambda$ of $n$},\qquad
  G_m=\prod_{i=1}^{m-1}\frac{|\theta-i|}{\theta+i}\quad\text{for }m\ge1 .
\]
So $S(t)$ is the sum of $Q(\lambda)^2$ over all $\lambda\ne(n)$. We use the convention $\log0=-\infty$.

\begin{lemma}\label{lem:arms}
Let $\lambda$ be a partition of $n$.
\begin{enumerate}
\item[(a)] We have $\displaystyle\log Q(\lambda)\le\sum_{i=1}^nW(i)-W(\lambda)-r(\lambda)\gamma+tL$.
\item[(b)] Let $\lambda_1=n-k$ with $1\le k\le n/2$, and let $\varrho=(\lambda_2,\lambda_3,\dots)$ be the partition of $k$ that is
formed by the other rows. Then
\[
  \log Q(\lambda)\le\frac{2tk^2}{n+\theta}-W(\varrho)-r(\varrho)\gamma .
\]
\item[(c)] Let $\lambda'_1=n-k$ with $0\le k\le n/2$, and let $\varrho$ be the partition of $k$ that is left when the first column
of $\lambda$ is removed. Then
\[
  \log Q(\lambda)\le t\log G_{n-k}+\frac{tk}\theta+\frac{2tk^2}{n+\theta}-W(\varrho)-r(\varrho)\gamma .
\]
\end{enumerate}
\end{lemma}

For $k=0$ the partition $\varrho$ is empty, and we put $W(\varrho)=r(\varrho)=0$.

\begin{proof}
(a) We have $|\theta+c(u)|\le\theta+|c(u)|$ for every cell $u$, and
\[
  \prod_{i=0}^{n-1}(\theta+i)=\frac\theta{\theta+n}\prod_{i=1}^n(\theta+i)=e^{-L}\prod_{i=1}^n(\theta+i).
\]
The $r=r(\lambda)$ cells on the diagonal have content $0$. So \eqref{eq:beta} and \eqref{eq:dim} give
\[
  \log Q(\lambda)\le\sum_{i=1}^n\bigl(\log i-t\log(\theta+i)\bigr)+\sum_l\sum_{s=1}^l\bigl(t\log(\theta+s)-\log s\bigr)+rt\log\theta+tL ,
\]
where $l$ runs through the lengths of the arms of $\lambda$. By \eqref{eq:W} we have $\log s-t\log(\theta+s)=W(s)-A$ with
$A=t\log(\theta+n)-\log n$. The double sum has $n-r$ terms. Hence the right side is equal to
\[
  \sum_{i=1}^nW(i)-W(\lambda)-nA+(n-r)A+rt\log\theta+tL=\sum_{i=1}^nW(i)-W(\lambda)-r\bigl(A-t\log\theta\bigr)+tL ,
\]
and $A-t\log\theta=tL-\log n=\gamma$.

(b) A standard tableau of shape $\lambda$ is determined by the set of the entries of its first row and by the order of the other
entries. So $f^\lambda\le\binom nkf^\varrho\le n^k/\prod_ll!$, where now $l$ runs through the lengths of the arms of
$\varrho$, by \eqref{eq:dim}. The cells of the first row of $\lambda$ contribute the factors $\theta,\theta+1,\dots,\theta+n-k-1$ to the
numerator in \eqref{eq:beta}, and these cancel with the first $n-k$ factors of the denominator. A cell with the content $c$ in
$\varrho$ has the content $c-1$ in $\lambda$, and $|\theta+c-1|\le\theta+|c|$ because $\theta>1$. The other factors of the denominator
are $\theta+n-1-j$ with $0\le j<k$. They are at least $\theta+n-k\ge\frac12(\theta+n)$, and so
\[
  \prod_{j=0}^{k-1}\frac{\theta+n}{\theta+n-1-j}=\prod_{j=0}^{k-1}\Bigl(1+\frac{j+1}{\theta+n-1-j}\Bigr)
  \le\exp\Bigl(\frac{k(k+1)}2\cdot\frac2{\theta+n}\Bigr)\le\exp\Bigl(\frac{2k^2}{\theta+n}\Bigr).
\]
Together we get
\[
  Q(\lambda)\le\exp\Bigl(\frac{2tk^2}{\theta+n}\Bigr)\,\frac{n^k}{\prod_ll!}\,\prod_{u\in\varrho}\Bigl(\frac{\theta+|c(u)|}{\theta+n}\Bigr)^t ,
\]
where $c(u)$ is the content in $\varrho$. We distribute the factor $n^k/\prod_ll!$ among the $k$ cells of $\varrho$. A cell on
the diagonal gets $n$, and a cell at place $s$ of an arm gets $n/s$. Then every cell on the diagonal contributes the factor
$n(\theta/(\theta+n))^t=e^{-\gamma}$, and a cell at place $s$ contributes $e^{-W(s)}$.

(c) Since $f^\lambda=f^{\lambda'}$, we have again $f^\lambda\le\binom nkf^\varrho\le n^k/\prod_ll!$. The cells of the first column of
$\lambda$ have the contents $0,-1,\dots,-(n-k-1)$. Together with the first $n-k$ factors of the denominator in \eqref{eq:beta} they
contribute the factor $G_{n-k}$ to $|\beta_\lambda|$. A cell with the content $c$ in $\varrho$ has the content $c+1$ in $\lambda$,
and $|\theta+c+1|\le\theta+|c|+1\le(\theta+|c|)\bigl(1+\frac1\theta\bigr)\le(\theta+|c|)\,e^{1/\theta}$. The rest is as in (b).
\end{proof}

Now we fix a number $\eps$ with $0<\eps\le e^{-7}$ and put $M=\frac12\log\frac1\eps$. So $M\ge\frac72$.
We divide the partitions $\lambda\ne(n)$ of $n$ into three classes. The \emph{near} class consists of those with
$\lambda_1\ge(1-\eps)n$, the \emph{column} class of those with $\lambda_1<(1-\eps)n$ and $\lambda'_1\ge(1-\eps)n$, and all others form the
\emph{far} class. Let $S_{\mathrm{near}}$, $S_{\mathrm{col}}$ and $S_{\mathrm{far}}$ be the sums of $Q(\lambda)^2$ over these classes. In
the next three sections we show that
\begin{equation}\label{eq:three}
  \limsup_{n\to\infty}S_{\mathrm{near}}\le2\eps^{4/5},\qquad S_{\mathrm{col}}\to0,\qquad S_{\mathrm{far}}\to0 .
\end{equation}

\section{Partitions with a long first row}\label{sec:near}

\begin{lemma}\label{lem:W}
For $n$ large, $W(1)\ge\gamma-2$, and
\begin{equation}\label{eq:Wlarge}
  W(s)\ge\frac{4\eps tn}{n+\theta}+M\qquad\text{for }n^{1/4}\le s\le\eps n .
\end{equation}
Moreover, for $n$ large, $W(s)\ge M$ for $1\le s\le\eps n$.
\end{lemma}

\begin{proof}
By \eqref{eq:W} we have $W(1)=tL-t\log(1+\frac1\theta)-\log n\ge\gamma-\frac t\theta\ge\gamma-2$. For \eqref{eq:Wlarge} we only have to look at
the two ends of the interval, by \eqref{eq:unimodal}. If $n$ is large, then $\gamma\ge\omega\ge M+2$. So the last claim follows from
the other two and from \eqref{eq:unimodal} on the interval $[1,\eps n]$.

\smallskip
\emph{The left end.} We have $W(n^{1/4})=tL-t\log\bigl(1+\frac{n^{1/4}}\theta\bigr)-\frac34\log n$. If $\theta\ge n^{1/3}$, then
$\log n\le tL$ and \eqref{eq:A3} give
\[
  W(n^{1/4})\ge\frac14tL-\frac{tn^{1/4}}\theta\ge\frac14tL-3\log(n+1)\bigl(n^{-1/12}+n^{-3/4}\bigr).
\]
The last term tends to $0$. If $\theta<n^{1/3}$, then $t=2$ and $\theta+n^{1/4}\le2n^{1/3}$, and so
\[
  W(n^{1/4})=2\log\frac{\theta+n}{\theta+n^{1/4}}-\frac34\log n\ge2\log\frac{n^{2/3}}2-\frac34\log n=\frac7{12}\log n-2\log2 .
\]
In both cases $W(n^{1/4})\ge\frac18tL$ for $n$ large, by \eqref{eq:A1}. On the other hand, $\frac{4\eps tn}{n+\theta}\le4\eps tL\le\frac1{16}tL$
by \eqref{eq:A3}, because $\eps\le\frac1{64}$. So the difference is at least $\frac1{16}tL\ge\frac1{16}\log n$, and this is at least $M$ for
$n$ large.

\smallskip
\emph{The right end.} Let $y=\log\frac{1+x}{1+\eps x}$. Then $W(\eps n)=ty-\log\frac1\eps=ty-2M$. From $\log(1+u)\ge u/(1+u)$ with
$u=(1-\eps)x/(1+\eps x)$ we get $y\ge\frac{(1-\eps)x}{1+x}\ge\frac12\cdot\frac n{n+\theta}$. So
$\frac{4\eps tn}{n+\theta}\le8\eps ty\le\frac18ty$, and it remains to show that $\frac78ty-2M\ge M$, that is, $\frac78ty\ge3M$, for $n$
large. If $x\ge3/\eps$, then $1+\eps x\ge4$, and
\[
  \frac{1+x}{1+\eps x}=\frac1\eps\Bigl(1-\frac{1-\eps}{1+\eps x}\Bigr)\ge\frac3{4\eps}\ge\eps^{-9/10},
\]
because $\eps^{1/10}\le e^{-7/10}<\frac34$. So $y\ge\frac95M$, and with $t\ge2$ we get $\frac78ty\ge\frac{63}{20}M$. If $x<3/\eps$, then
$t\ge\log n/L\ge\log n/x$ by \eqref{eq:L}, and
\[
  ty\ge\frac{\log n}x\cdot\frac{(1-\eps)x}{1+x}\ge\frac{\log n}{2(1+3/\eps)}\to\infty .\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:rho}
For $n$ large, the inequality
\[
  W(\varrho)+r(\varrho)\gamma-\frac{2tk^2}{n+\theta}\ge\frac45kM
\]
holds for all $k$ with $1\le k\le\eps n$ and all partitions $\varrho$ of $k$.
\end{lemma}

\begin{proof}
Let $r=r(\varrho)$. All arms of $\varrho$ are shorter than $\eps n$, so by Lemma~\ref{lem:W} the $k-r$ terms of the sum
$W(\varrho)$ are at least $M$. Moreover $\gamma\ge M$ for $n$ large. Hence $W(\varrho)+r\gamma\ge kM$.

If $k\le n/(\log n)^2$, then \eqref{eq:A3} gives
\[
  \frac{2tk^2}{n+\theta}=\frac{2k^2}n\cdot\frac{tn}{n+\theta}\le\frac{2k}{(\log n)^2}\cdot3\log(n+1)\le\frac k5
\]
for $n$ large, and the claim follows, since $M\ge1$.

Let $k>n/(\log n)^2$. The number of cells of $\varrho$ that are on the diagonal or at a place $s<n^{1/4}$ is at most
$r+2rn^{1/4}\le3rn^{1/4}\le3n^{3/4}$, because there are $2r$ arms and $r\le\sqrt k\le\sqrt n$. For $n$ large this is at most $k/10$. The
other cells, at least $\frac9{10}k$ of them, are at places $s$ with $n^{1/4}\le s\le\eps n$, and \eqref{eq:Wlarge} holds for them. All
terms are positive, so $W(\varrho)+r\gamma\ge\frac9{10}k\bigl(\frac{4\eps tn}{n+\theta}+M\bigr)$. Since $k\le\eps n$, we have
$\frac{2tk^2}{n+\theta}\le\frac{2\eps tnk}{n+\theta}\le\frac9{10}k\cdot\frac{4\eps tn}{n+\theta}$. So the left side in the lemma is at least
$\frac9{10}kM$.
\end{proof}

Let $\lambda$ be in the near class. Then $\lambda_1=n-k$ with $1\le k\le\eps n$. Lemma~\ref{lem:arms}(b) and Lemma~\ref{lem:rho} give
$Q(\lambda)\le e^{-4kM/5}$ for $n$ large. There are at most $2^{k-1}$ partitions of $k$. Put $q=2e^{-8M/5}$. Since $M\ge\frac72$, we have
$q<\frac12$, and
\begin{equation}\label{eq:near}
  S_{\mathrm{near}}\le\sum_{k\ge1}2^{k-1}e^{-8kM/5}=\frac12\sum_{k\ge1}q^k\le q=2\eps^{4/5}
\end{equation}
for $n$ large. This is the first part of \eqref{eq:three}.

\section{Partitions with a long first column}\label{sec:column}

Let $\lambda$ be in the column class. Then $\lambda'_1=n-k$ with $0\le k\le\eps n$. By Lemma~\ref{lem:arms}(c), Lemma~\ref{lem:rho} and
$t/\theta\le2$ we have $Q(\lambda)\le G_{n-k}^te^{2k-4kM/5}$ for $n$ large. All factors of $G_{n-k}$ are at most $1$, so
$G_{n-k}\le G:=G_{\lceil n/2\rceil}$. Hence
\[
  S_{\mathrm{col}}\le G^{2t}\Bigl(1+\sum_{k\ge1}2^{k-1}e^{4k-8kM/5}\Bigr)\le2G^{2t},
\]
because $2e^{4-8M/5}\le2e^{-8/5}<\frac12$. It remains to show that $G^t\to0$.

For $0<u<1$ we have $\log\frac{1+u}{1-u}\ge2u$. We use this with $u=i/\theta$ for $i<\theta$ and with $u=\theta/i$ for $i>\theta$. If $\theta$
is one of the integers $i$ in the product $G$, then $G=0$ and there is nothing to show. Otherwise we get, for $n\ge6$, when
$\lceil n/2\rceil-1\ge n/3$,
\begin{equation}\label{eq:G}
  -\log G\ge2\sum_{1\le i\le n/3}\min\Bigl\{\frac i\theta,\frac\theta i\Bigr\}.
\end{equation}

If $\theta\ge n/6$, then the terms with $i\le n/6$ give $-\log G\ge\frac1\theta\lfloor n/6\rfloor^2\ge\frac{n^2}{49\theta}$ for $n$ large. By
\eqref{eq:L} we have $t\ge\log n/L\ge\theta\log n/n$. So $-t\log G\ge\frac1{49}n\log n$.

If $\theta<n/6$, then the terms with $\theta\le i\le n/3$ give
\[
  -\log G\ge2\theta\sum_{\theta\le i\le n/3}\frac1i\ge2\theta\log\frac{n/3}{\theta+1},
\]
and since $t\ge2$, we have $-t\log G\ge4g(\theta)$ with $g(\theta)=\theta\log\frac n{3(\theta+1)}$. The second derivative
$g''(\theta)=-(\theta+2)/(\theta+1)^2$ is negative. So on the interval $[1,n/6]$ the function $g$ is at least the smaller one of
the numbers $g(1)=\log\frac n6$ and $g(\frac n6)=\frac n6\log\frac{2n}{n+6}$. Both tend to infinity. Therefore $G^t\to0$ in all
cases, and $S_{\mathrm{col}}\to0$.

This also shows that the product in \eqref{eq:mixture} tends to $0$ if $e_n\to0$, because $|\beta_{(1^n)}|=G_n\le G$, and $t_n\ge t$.

\section{All other partitions}\label{sec:far}

For $y>0$ let
\[
  \Phi(y)=\frac1y\int_0^y\log(1+u)\,du=\log(1+y)-1+\frac{\log(1+y)}y,\qquad\psi(y)=y\,\Phi'(y)=1-\frac{\log(1+y)}y .
\]
We need the following facts, for all $y>0$:
\begin{gather}
  \log(1+y)-1\le\Phi(y)\le\log(1+y),\qquad\frac12\log(1+y)\le\Phi(y)\le\frac y2,\label{eq:Phi}\\
  \psi\text{ is increasing},\qquad\psi(10)>\frac34,\qquad\psi(y)\ge\frac y{2(1+y)} .\label{eq:psi}
\end{gather}
The first line follows from the definition, since $u\mapsto\log(1+u)$ is increasing and concave and at most $u$. The function
$\psi$ increases because $\log(1+y)/y$ decreases, and $\psi(10)=1-\frac1{10}\log11>\frac34$. The last inequality is equivalent to
$\log(1+y)\le\frac12\bigl(1+y-\frac1{1+y}\bigr)$. Here both sides are $0$ for $y=0$, and the derivative of the left side,
$\frac1{1+y}$, is at most the derivative $\frac12\bigl(1+\frac1{(1+y)^2}\bigr)$ of the right side.

\subsection*{Sums and integrals}

For $0<l\le n$ let
\begin{equation}\label{eq:J}
  J(l)=\int_0^lW(s)\,ds=l\Bigl(t\bigl(L-\Phi(l/\theta)\bigr)-\log\frac nl-1\Bigr),
\end{equation}
and for $0<p\le1$ let
\begin{equation}\label{eq:Delta}
  \Delta(p)=\frac{J(pn)}{pn}-\frac{J(n)}n=t\bigl(\Phi(x)-\Phi(px)\bigr)-\log\frac1p .
\end{equation}
For integers $l$ with $1\le l\le n$ we have
\begin{equation}\label{eq:sums}
  \sum_{s=1}^lW(s)\ge J(l)-tL,\qquad\sum_{i=1}^nW(i)\le J(n)+\log n+1 .
\end{equation}
Indeed, $W(s)=t\log(\theta+n)-\log n+\log s-t\log(\theta+s)$, and we can compare the sums of the last two terms with integrals. For
the first inequality we use $\log l!\ge l\log l-l$ and
\[
  \sum_{s=1}^l\log(\theta+s)\le\int_0^l\log(\theta+s)\,ds+\log\frac{\theta+l}\theta ,
\]
where the last logarithm is at most $L$. For the second one we use $\log n!\le n\log n-n+\log n+1$ and
$\sum_{i=1}^n\log(\theta+i)\ge\int_0^n\log(\theta+s)\,ds$.

Let $\lambda$ be a partition of $n$ and $r=r(\lambda)$. We insert \eqref{eq:sums} in Lemma~\ref{lem:arms}(a). In the following sums $l$
runs through the lengths of the nonempty arms of $\lambda$. There are at most $2r$ of them, and $\sum_ll=n-r$. By \eqref{eq:Delta} we
have $J(l)=l\Delta(l/n)+\frac lnJ(n)$. So
\[
  \log Q(\lambda)\le J(n)+\log n+1-\sum_ll\,\Delta(l/n)-\frac{n-r}nJ(n)+2r\,tL-r\gamma+tL .
\]
Since $J(n)/n=t(L-\Phi(x))-1\le tL$ and $\gamma\ge0$, we get
\begin{equation}\label{eq:far}
  \log Q(\lambda)\le-\sum_ll\,\Delta(l/n)+(3r+1)\,tL+\log n+1 .
\end{equation}
We have $r\le\sqrt n$ and $tL\le3\log(n+1)$. So the terms after the sum are at most $o(n)$, uniformly for all $\lambda$.

\subsection*{The function \texorpdfstring{$\Delta$}{Delta}}

\begin{lemma}\label{lem:Delta}
Let $\eta=\min\bigl\{1,\frac12\log\frac1{1-\eps}\bigr\}$ and $K_n=\min\bigl\{\frac12\omega_n-1,\frac18\log n\bigr\}$. For $n$ large
\begin{equation}\label{eq:Deltabound}
\begin{aligned}
  \Delta(p)&\ge\eta&&\text{if }n^{-1/2}\le p\le1-\eps,\\
  \Delta(p)&\ge K_n-\log\frac{n^{-1/2}}p&&\text{if }0<p<n^{-1/2}.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
From $y\,\Phi'(y)=\psi(y)$ we get
\begin{equation}\label{eq:difference}
  \Phi(x)-\Phi(px)=\int_{px}^x\psi(y)\,\frac{dy}y .
\end{equation}
We shall often use $tL\ge\log n+\omega$, $t\ge2$ and
\begin{equation}\label{eq:logp}
  \log\frac1p=\frac12\log n+\log\frac{n^{-1/2}}p .
\end{equation}
The last logarithm is positive for $p<n^{-1/2}$ and not positive for $p\ge n^{-1/2}$. Since $K_n\to\infty$, we have $K_n\ge\eta$ for $n$
large. So a bound of the form $\Delta(p)\ge K_n-\log(n^{-1/2}/p)$ is enough for both lines of \eqref{eq:Deltabound}. Put
$x_0=e^{24}$.

\smallskip
\emph{Case} 1: $x\ge x_0$ and $px\ge10$. By \eqref{eq:psi} we have $\psi\ge\frac34$ in \eqref{eq:difference}, so
$\Phi(x)-\Phi(px)\ge\frac34\log\frac1p$ and $\Delta(p)\ge\bigl(\frac34t-1\bigr)\log\frac1p\ge\frac12\log\frac1p$. This is at least $\eta$ for
$p\le1-\eps$, and it is at least $\frac14\log n\ge K_n$ for $p<n^{-1/2}$.

\smallskip
\emph{Case} 2: $x\ge x_0$ and $px<10$. By \eqref{eq:Phi} we have $\Phi(x)\ge L-1$ and $\Phi(px)\le\log11<2.4$. Since $L\ge24$, it
follows that $\Phi(x)-\Phi(px)\ge L-3.4\ge\frac56L$, and with \eqref{eq:logp}
\[
  \Delta(p)\ge\frac56tL-\log\frac1p\ge\frac56\log n-\log\frac1p=\frac13\log n-\log\frac{n^{-1/2}}p .
\]

\smallskip
\emph{Case} 3: $x<x_0$. Let $p_0=\frac1{4(1+x_0)}$. If $p_0\le p\le1-\eps$, then \eqref{eq:psi} gives
\[
  \Phi(x)-\Phi(px)\ge\int_{px}^x\frac{dy}{2(1+y)}\ge\frac{\eps x}{2(1+x_0)} .
\]
Since $t\ge\log n/L\ge\log n/x$, we get $\Delta(p)\ge\frac{\eps\log n}{2(1+x_0)}-\log\frac1{p_0}$. This tends to infinity, so it is at least
$\eta$ for $n$ large, and $p\ge n^{-1/2}$ for $n$ large.

Let $p<p_0$. By \eqref{eq:Phi} we have $\Phi(x)\ge\frac12L$ and $\Phi(px)\le\frac12px$, and \eqref{eq:L} gives
$x\le(1+x)L\le(1+x_0)L$. Hence
\[
  \Delta(p)\ge\frac12tL\bigl(1-p(1+x_0)\bigr)-\log\frac1p .
\]
If $p\ge n^{-1/4}$, then $p(1+x_0)<\frac14$ shows that this is at least $\frac38\log n-\frac14\log n=\frac18\log n\ge\eta$ for $n$ large. If
$p<n^{-1/4}$, then $tL\,p(1+x_0)\le3\log(n+1)\,n^{-1/4}(1+x_0)$ tends to $0$, so it is at most $2$ for $n$ large, and
\[
  \Delta(p)\ge\frac12(\log n+\omega)-1-\log\frac1p=\frac12\omega-1-\log\frac{n^{-1/2}}p\ge K_n-\log\frac{n^{-1/2}}p .\qedhere
\]
\end{proof}

\subsection*{The end of the proof}

Let $\lambda$ be in the far class. Then $\lambda_1<(1-\eps)n$ and $\lambda'_1<(1-\eps)n$, so all arms are shorter than $(1-\eps)n$. Let
$v=\sqrt n\,e^{-K_n/2}$. We use Lemma~\ref{lem:Delta} with $p=l/n$. Then $n^{-1/2}/p=\sqrt n/l$. For the arms with $l\ge\sqrt n$ we have
$\Delta(l/n)\ge\eta$. For the arms with $v\le l<\sqrt n$ we have $\log(\sqrt n/l)\le\frac12K_n$, and $\Delta(l/n)\ge\frac12K_n\ge\eta$ for $n$
large.

There remain the arms with $1\le l<v$. For them we only use $\Delta(l/n)\ge-\log(\sqrt n/l)$. Every number is the length of at most
two arms. So these arms have together at most $2(1+2+\dots+\lfloor v\rfloor)\le v(v+1)$ cells. For $n$ large we have $K_n\ge2$, so
$v\le\sqrt n/e$, and the function $l\log(\sqrt n/l)$ increases on $(0,v]$. Therefore
\[
  \sum_{l<v}l\,\Delta(l/n)\ge-2v\cdot v\log\frac{\sqrt n}v=-v^2K_n=-nK_ne^{-K_n} .
\]
The numbers $v(v+1)\le ne^{-K_n}+\sqrt n$ and $nK_ne^{-K_n}$ are both $o(n)$. So for $n$ large the sum over all nonempty arms is
\[
  \sum_ll\,\Delta(l/n)\ge\eta\bigl(n-r-v(v+1)\bigr)-nK_ne^{-K_n}\ge\frac\eta2n ,
\]
and \eqref{eq:far} gives $Q(\lambda)\le e^{-\eta n/3}$ for all $\lambda$ in the far class, if $n$ is large. The number $p(n)$ of partitions
of $n$ is at most $e^{3\sqrt n}$. (Put $z=e^{-1/\sqrt n}$ in $p(n)z^n\le\prod_{k\ge1}(1-z^k)^{-1}\le\exp\bigl(\frac{\pi^2}6\cdot\frac z{1-z}\bigr)$.)
Hence $S_{\mathrm{far}}\le e^{3\sqrt n-2\eta n/3}\to0$.

So all three parts of \eqref{eq:three} are proved, and $\limsup S(t)\le2\eps^{4/5}$. The numbers $S(t)$ do not depend on $\eps$, and
$\eps$ can be any number in $(0,e^{-7}]$. Therefore $S(t)\to0$. This is \eqref{eq:goal}, and the proof of
Theorem~\ref{thm:main} is complete.

\section{Questions}\label{sec:questions}

\emph{The distance at the critical time.} Let $t_n\ge2$ and $e_n\to a$ with $0<a<\infty$. Is it true that $d_n(t_n)$ tends to the
total variation distance between the Poisson distributions with the means $1+a$ and $1$? This is what the numbers of fixed
points alone would give, if they are asymptotically Poisson distributed. The answer is yes for random transpositions
\cite{Te20}, and Teyssier proved the same for all conjugacy classes of permutations with at least $\delta n$ fixed points and for
random involutions \cite{Te26}. The methods of \cite{OTT} and \cite{Te26} may also work here if $\theta_n/n$ stays between two
positive constants. We do not know what happens for $\theta_n=o(n)$. The numbers $P$ in Table~\ref{tab:n20} are the distances
between the Poisson distributions with the means $1+m$ and $1$, where $1+m$ is the expected number of fixed points after
$t$ steps, see~\eqref{eq:m}. For $t_n=1$ the answer is no: if $\theta>1$ is fixed, then $e_n\to\theta$ but $d_n(1)\to1$.

\emph{Parameters below $1$.} Let $0<\theta<1$. Then the sign of the walk matters. After $t$ steps the difference between the
probabilities of an even and of an odd permutation is $\beta_{(1^n)}^t$ with
$\beta_{(1^n)}=\prod_{i=1}^{n-1}\frac{\theta-i}{\theta+i}$, and so $d_n(t)\ge\frac12|\beta_{(1^n)}|^t$. The argument for part (i) in
Section~\ref{sec:known} also works for $0<\theta\le1$. It shows that $d_n(t)-\frac12|\beta_{(1^n)}|^t$ tends to $0$ as $n\to\infty$,
uniformly for $0<\theta\le1$ and $t\ge2$. Is there an elementary proof, like the one in this paper?

\emph{An explicit bound.} Our proof says nothing about a given $n$, because it works only for enormous $n$. Is
$d_n(t)\le n(\theta/(n+\theta))^t$ for all $n$, all $\theta>1$ and all $t\ge1$? A constant factor smaller than $1$ on the right side is
impossible: for $t=1$ and fixed $\theta$ the left side tends to $1$ and the right side to $\theta$, which can be close to $1$. In
all cases that we computed, with $n\le60$, the quotient of the two sides is at most $0.361$. This is weak evidence, since for
$t=1$ the limits are approached very slowly.

\section{Programs}\label{sec:programs}

Two programs in Python accompany this paper as ancillary files. They need no other packages. The proof does not use them.

The program \file{verify.py} works with whole numbers and fractions only. For $n=3,4,5$ it computes the distribution of the
walk after up to $4$ steps on the whole group and compares it with \eqref{eq:trace} and \eqref{eq:S} and with the two moments of
the number of fixed points in Section~\ref{sec:lower}. It tests the three inequalities of Lemma~\ref{lem:arms} for all
partitions of $n=2,\dots,14$, for $5$ values of $\theta$ and $4$ values of $t$. Then it computes Table~\ref{tab:n20} from the
characters of $S_{20}$, and the quotients in the third question for $n\le12$. (The quotients for larger $n$ come from a
separate computation.)

The program \file{second\_check.py} shares no code with the first one. For $n\le6$ it follows the walk by transpositions, as
in the introduction. It finds the distances in Table~\ref{tab:n20} in another way, and it tests Lemma~\ref{lem:arms},
\eqref{eq:sums} and \eqref{eq:far} for random partitions of numbers up to $400$. Lemma~\ref{lem:W} and Lemma~\ref{lem:Delta} hold
for $n$ large. The program tests them in floating point arithmetic with $\eps=e^{-7}$, for $n$ between $10^{30}$ and $10^{300}$
and many $\theta$.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}